\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[letterpaper,margin=1.08in,top=1.02in,bottom=1.06in,headheight=15pt,headsep=15pt,footskip=31pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,graphicx,xcolor,fancyhdr}
\definecolor{ink}{HTML}{172E3D}
\definecolor{accent}{HTML}{155E67}
\definecolor{slate}{HTML}{445C69}
\usepackage[colorlinks=true,linkcolor=accent,urlcolor=accent,citecolor=accent]{hyperref}
\hypersetup{pdftitle={The sharp LPT ratio on two machines with a shared loading and unloading server},pdfauthor={Joshua Wicoff},pdfsubject={A sharp bound for every fixed integer service time of at least two}}
\fancypagestyle{first}{\fancyhead{}}

\newcommand{\sect}[2]{\par\addvspace{9pt}{\raggedright\large\bfseries\color{ink}#1\quad #2\par}\nobreak}
\newcommand{\lead}[1]{\textbf{\color{ink}#1.}\enspace}
\newcommand{\fin}{\unskip\nobreak\hfill\(\square\)}

\newcommand{\refitem}[1]{\par\hangindent=1.8em\hangafter=1\makebox[1.8em][l]{[#1]}\ignorespaces}
\begin{document}\thispagestyle{first}
\begingroup\centering
{\LARGE\bfseries\color{ink}The sharp LPT ratio on two machines\\[3pt]with a shared loading and unloading server\par}
\vspace{3pt}{\large Joshua Wicoff\par}
{\small Independent Researcher\quad$\cdot$\quad\href{https://orcid.org/0009-0004-8884-2305}{ORCID 0009-0004-8884-2305}\quad$\cdot$\quad\href{https://joshuawicoff.com/contact/}{Contact}\par}
\endgroup
\begingroup\small\lead{Abstract}We determine the exact worst-case makespan ratio of the longest-processing-time rule on two identical machines with one shared server for loading and unloading. For each fixed integer service time \(s\ge2\), with positive integral processing times and immediate unloading, the supremum is \(3/2\). Every finite nonempty instance has ratio strictly below \(3/2\). A family with two large jobs and two growing groups of short jobs approaches the bound. We prove the upper estimate by accounting simultaneously for unused machine time and unused server time in an optimum.\par\endgroup

\sect{1}{The rule and the result}
A job with processing time \(p\) occupies one machine for \(e=p+2s\) consecutive time units. If it starts at \(t\), it uses the common server on \([t,t+s)\) for loading and \([t+e-s,t+e)\) for unloading. Processing occupies the intervening interval. Neither waiting inside the job nor simultaneous server operations are allowed. Start times are nonnegative. The two machines are identical, \(p\) is a positive integer, and the integer \(s\ge2\) is fixed.

We use the LPT rule of Hasani and Werner [1]. Process the list in nonincreasing order of \(p\), breaking job ties in any fixed order. Assign the next job to the machine with smaller current completion time, using a fixed machine index on a tie. Append it at the earliest time at or after that completion for which both server operations fit. In particular the rule does not insert jobs into earlier gaps.

Let \(G\) be its makespan and \(O\) the optimum without the list restriction. Call a job long if \(p\ge s\), equivalently \(e\ge3s\), and short otherwise. Hasani and Werner [1, \S5] determine the long-only ratio \((11s-3)/(8s-2)\) and give an unrestricted upper bound \((13s-2)/(8s)\). They ask for the exact unrestricted ratio and the asymptotic effect of short jobs.

\lead{Theorem}For every fixed integer \(s\ge2\),
\[
 \sup_{I\ \mathrm{finite,\ nonempty}}\frac{G(I)}{O(I)}=\frac32,
 \qquad 2G(I)<3O(I)\quad\text{for each such }I .
\]
Thus allowing short jobs raises the limiting worst-case ratio from \(11/8\) to \(3/2\). At \(s=2\) the earlier upper bound is already \(3/2\).

The block analysis and machine and server bounds below follow [1, \S5 and Appendix A]. We include the needed estimates to make the proof self-contained. The key to the sharp bound is to retain the slack in both capacity bounds and examine one potentially costly job in an optimal schedule.

\sect{2}{A family approaching the supremum}
For an integer \(m\ge1\) put \(d=2s+1\) and \(a=3s+md\). Use the following total lengths, including both operations.
\[
\begin{array}{lrrr}
\toprule
 &\text{Multiplicity}& e & p\\
\midrule
 \text{Large}&2&a&s+md\\
 \text{Middle}&1&4s&2s\\
 \text{Short}&2m&d&1\\
\bottomrule
\end{array}
\]
Here \(a>4s>d\). The large jobs start at \(0\) and \(s\) and finish at \(a\) and \(a+s\). Their final unloads are adjacent. The middle job goes to machine 1, waits for the second unload, and runs from \(a+s\) to \(a+5s\).

No server operation of another job can take place during a short job. Indeed its load and unload are reserved, and the interval between them has length strictly less than \(s\). Thus a short job overlapping the middle job would have to fit inside its processing interval. That interval has length \(2s=d-1\). The first short job therefore waits until \(a+5s\), and the remaining ones run serially. We obtain
\[
 G=a+5s+2md=8s+3md .
\]

For the optimum, run the two large jobs consecutively on machine 1 over \([0,2a)\). On machine 2 use the following consecutive schedule.
\[
\begin{array}{lll}
\toprule
\text{Start}&\text{Finish}&\text{Jobs}\\
\midrule
 s&a-2s&m\ \text{short jobs}\\
 a-2s&a+2s&\text{middle job}\\
 a+2s&2a-s&m\ \text{short jobs}\\
\bottomrule
\end{array}
\]
Each short group lies inside the corresponding large processing interval. The central four server operations start at \(a-2s,a-s,a,a+s\), respectively loading the middle job, unloading the first large job, loading the second large job and unloading the middle job. The schedule is feasible. The server must spend \(2s(2m+3)\) units on operations and remain idle on the \(2m\) disjoint unit processing intervals of short jobs. Hence
\[
 O=6s+2md=2a,\qquad \frac GO=\frac32-\frac{s}{6s+2md}.
\]
Letting \(m\) grow at fixed \(s\) gives the lower bound.

\sect{3}{The state of the greedy schedule}
A block starts at time zero or when a job waits until the later machine completion and starts there. Call this a reset and use that later completion as the new time origin. At a reset the other machine's previous work ends exactly at the origin. All earlier work is over. A block of duration \(L\) and total job length \(V\) has aggregate idle time \(I=2L-V\). We also use this accounting for a block in progress, taking \(L\) up to the latest completion so far.

Two adjacent final unloads close a block. The earlier machine becomes free at the start of the other unload, so any next load must wait until its end.

\lead{First pair}Let \(a\ge b\) be the first two proposed lengths, with \(a\) starting at zero. The earliest possible second start is \(s\). If \(a-b\ge2s\), that start works, with the second job ending by \(a-s\). Equality closes the block with \(I=2s\). If \(a-b<2s\), the second unload must follow the first. Its earliest candidate start for the job is \(a+s-b\), with load ending by \(a-s\) precisely when \(b\ge3s\). In that case the unloads are adjacent and \(I=2s+a-b<4s\). Otherwise \(b\) starts a new block at \(a\).

\lead{Open state}After a nonclosing pair the two completion times are \(u=s+b<v=a\). Writing \(\Delta=v-u\), we have
\[
 \Delta>s,\qquad I=s+\Delta,\qquad
 \text{the only server reservation after }u\text{ is }[v-s,v). \tag{1}
\]
These properties persist until closure or reset. Indeed \(\Delta<2s\) forces a wait to \(v\). For \(\Delta\ge2s\), consider the proposed length \(e\).
\begin{itemize}\setlength{\itemsep}{3pt}\setlength{\parskip}{0pt}
\item If \(e\le\Delta-s\) or \(e\ge\Delta+s\), the job starts at \(u\). The new gap is \(|\Delta-e|\). In the first case the latest completion stays fixed and \(I\) falls by \(e\). In the second it grows by \(e-\Delta\) and \(I\) changes by \(e-2\Delta\). Thus the new idle is \(s+|\Delta-e|\). Equality at either boundary closes the block. Otherwise (1) holds, since the new load finishes by \(v-s\) and only the later unload remains after the earlier completion.
\item For \(\Delta-s<e<\Delta+s\), a start at \(u\) would conflict at unloading. The first possible delayed start before the reserved unload is \(v+s-e\). Its load fits by \(v-s\) precisely if \(e\ge3s\). Then the block closes with \(I=2s+(\Delta+s-e)<4s\). Otherwise the job starts a new block at \(v\).
\end{itemize}
In (1) the gap never exceeds \(a-s\). Initially it is \(a-s-b\). A subsequent nonclosing gap is smaller than the last gap or equals \(e-\Delta<a-s\), since \(e\le a\).

\sect{4}{Long jobs alone}
For total length \(W\) on two machines, \(2O\ge W+2s\). During the first load and last unload at least one machine is idle. We first show \(2G<3O\) for a nonempty list of long jobs.

Every block with a successor contains at least two jobs. If it ends in (1) with a forced wait, then \(\Delta<2s\), as a long job can use the delayed start in the conflict band. Hence \(I<3s\). If the block closes by adjacent unloads, \(I<4s\). In either case \(I\le V/2\). For a waiting block use \(V\ge6s\), and for a closure with at least three jobs use \(V\ge9s\). For a closing pair, idle is \(2s\) or
\[
 2s+(a-b)\le b+(a-b)/2=V/2,
\]
by \(b\ge3s\) and \(a-b<2s\) in the latter case. The same bounds apply if the last block closes. Summing then gives \(2G\le3W/2<3O\).

A last block consisting of a singleton or ending open has idle at most its first length \(a\), by (1) and the gap bound. If it is the only block, then \(2G\le W+a\le3O-2s\). Otherwise the predecessor has volume at least \(2a\) by the list order. These last two blocks together have idle less than \(4s+a\le3a/2+3s\), at most half their combined volume plus \(3s\). Summing with earlier blocks gives \(2G<3W/2+3s\le3O\).

\sect{5}{The short jobs}
A short job starting without a reset finishes by the start of the later unload. This follows from Section 3, since \(e<3s\) rules out the delayed crossing and also \(e\ge\Delta+s\) when \(\Delta\ge2s\). If no short job starts a block, deleting all short jobs leaves the greedy makespan unchanged and cannot increase the optimum. Section 4 suffices.

Otherwise split at the first block started by a short job, counting time zero as a possible start. Write \(d\) for the length of the short job starting this suffix. The suffix runs serially by the short-job observation in Section 2. Let \(k\) count the long jobs, \(E\) be their total length, \(S\) the short total length, \(R\) the short length embedded in the prefix and \(I\) the total prefix idle. Twice the prefix duration is \(E+R+I\), so
\[
 2G=E+2S+I-R .
\]
In an optimum put
\[
 M=2O-E-S-2s,\qquad H=O-2ks-S .
\]
Both are nonnegative. The first measures extra machine idle. For the second, each short job reserves its full duration against any other server use and the long jobs require \(2ks\) in operations. Thus \(H\) counts server idle outside short jobs. In particular
\[
 3O-2G=2ks+2s+M+H-I+R . \tag{2}
\]

An empty prefix gives strict positivity. Every prefix block before the last contains at least two long jobs and no short ones, and costs strictly less than \(4s\) in idle. This uses strictly less than its share of \(2ks\).

Suppose the last prefix block contains at least two jobs. Its idle is less than \(5s\). Indeed it either closed or had a gap \(\Delta<d+s\), with \(d<3s\). A larger or equal gap would permit an immediate start. Now use (1). With two or more long jobs this block has at least \(6s\) available including the extra \(2s\) in (2). With only one long job the block contains an embedded short job, so \(R>2s\) and the allowance \(4s+R\) also suffices.

\sect{6}{The last singleton}
A singleton ending the prefix has long length \(c\) and costs \(c\) in idle. By the first-pair rule \(c<d+2s<5s\). If \(c<4s\), (2) already gives strictness. Assume \(4s\le c<5s\) and examine this job in an optimum. Any short job overlapping it for positive time must lie wholly inside its processing interval, since neither operation of the long job can meet a short job.

\lead{No overlapping short job}The processing interval of length \(c-2s<3s\) contains at most two server operations. Every operation meeting its interior in positive length is contained in it because of the flanking load and unload. Hence \(H\ge c-4s\), which supplies the amount needed in (2). A preceding block gives strict slack. If there is none, \(c\) is the unique long job. It is isolated from all other jobs, including the job of length \(d\). A cut immediately before or after \(c\) separates two nonempty schedules. Each portion loses at least \(2s\) of machine capacity at its first load and last unload, so \(M\ge2s\) and the inequality is strict.

\lead{An overlapping short job}After placing the nested short job, less than \(s\) remains inside the processing interval of \(c\), since the short length exceeds \(2s\). No third job can have a server operation there, including inside the nested job. Thus no third job can start or finish strictly inside the span of \(c\). Nor can one span it, since both machines are occupied during nesting. The pair is isolated. The job of length \(d\) is too large to nest because \(d>c-2s\), so there is outside work. Cutting at a boundary of the pair with work on the other side gives two nonempty schedules as above. Therefore \(M\ge2s>c-4s\).

In both cases \(3O-2G>0\). Together with the family of Section 2 this proves the theorem. \fin

\par\addvspace{8pt}
\begingroup\small
\lead{Contributions}Joshua Wicoff directed the research. OpenAI GPT Astra generated the mathematical arguments, internal checks and manuscript. The proofs have not been independently verified by a human.
\par\addvspace{4pt}\lead{References}

\raggedright \refitem{1}K. Hasani and F. Werner. \href{https://arxiv.org/abs/2608.18837v1}{Minimizing the Makespan Approximately on Two Identical Parallel Machines with a Loading--Unloading Server}. arXiv:2608.18837v1, 2026. See the scheduling rule, the LPT analysis and Appendix A.
\par\endgroup
\end{document}